\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,textwidth=151mm,textheight=235mm,centering]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Local sign changes of quadratic twists of cusp forms and character sums},pdfauthor={Meng Tong}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\1}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Sc}{\operatorname{sc}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\Space}{\mathcal S_{k,N}}
\newcommand{\MM}{\mathcal M}

\newcommand{\K}{\mathcal K}
\newcommand{\F}{\mathcal F}
\newcommand{\GG}{\mathcal G}
\newcommand{\U}{\mathbf U}
\newcommand{\V}{\mathbf V}
\newcommand{\Zvec}{\mathbf Z}
\newcommand{\test}{C_c^\infty}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\inprob}{\xrightarrow{\ \Prob\ }}
\newcommand{\indist}{\Longrightarrow}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\eps}{\varepsilon}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\allowdisplaybreaks[1]
\title[Local sign changes of quadratic twists]{Local sign changes of quadratic twists\\
of cusp forms and character sums}
\author{Meng Tong}
\date{}

\begin{document}
\begin{abstract}
Fix an even weight $k\ge 2$ and a level $N$ for which the space of
cusp forms on $\Gamma_1(N)$ with real Fourier coefficients is nonzero.
For a prime $P$ chosen uniformly from $(X,2X]$, twist each form by
the Legendre symbol modulo $P$ and restrict it to the imaginary axis.
For any prescribed $T\to\infty$ with $T\le\log X/(\log\log X)^2$
and fixed $0<c<d$, the minimum number of strict sign changes in
$cT<-\log(2\pi\operatorname{Im} z)<dT$ over all nonzero forms
tends to infinity in probability. The form may depend on $P$.
The exceptional set may depend on $T$.
Take either the Legendre symbol above or the quadratic character of a
fundamental discriminant $D$ chosen uniformly from $X<|D|\le 2X$.
In $cT<\log y<dT$ the same conclusion holds for the minimum over all
nontrivial real linear combinations of the character sum and its
exponential smoothing. On the wider range $(\log q)^\alpha<\log y<(\log q)^\beta$,
where $q$ is the conductor and $0<\alpha<\beta<1$, the minimum count
divided by $\log\log q$ tends to infinity in probability. We deduce a
corresponding lower bound for sign-changing zeros of Fekete polynomials
near one. The proof combines a mean square estimate on a vertical line
with a dimension argument for inverse Laplace transforms.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Suppose that two real functions each change sign many times on an
interval. Their difference may be positive throughout that interval.
Consider, for example, the two oldforms $\Delta(z)$ and $\Delta(2z)$,
where $\Delta$ is the modular discriminant. After twisting by a
quadratic character of odd prime conductor, their values on the
imaginary axis are, up to a sign, the same function evaluated at
two different heights. Can we suppress its oscillations by choosing
a linear combination \emph{after} seeing the twist?

\subsection{Cusp forms}
Fix an even integer $k\ge 2$ and a positive integer $N$. Write
\[
 \Space=\{f\in S_k(\Gamma_1(N)): a_f(n)\in\R\text{ for all }n\},
 \qquad f(z)=\sum_{n\ge1}a_f(n)e^{2\pi i n z},
\]
and suppose that $\Space\ne 0$. For an odd prime $P$, put
$\chi_P(n)=(\frac nP)$ and
\[
 g_{f,P}(x)=\sum_{n\ge1}a_f(n)\chi_P(n)e^{-nx},\qquad x>0.
\]
Thus $g_{f,P}(x)$ is the coefficient twist evaluated at $ix/(2\pi)$.

For a real function $h$ on an interval $I$, let $\Sc_I(h)$ be the
supremum of the integers $r\ge0$ for which there are points
$x_0<\cdots<x_r$ in $I$ with $h(x_i)h(x_{i+1})<0$ for $0\le i<r$.
We set the count to zero if there is no change of sign. This
convention ignores zeros and applies also to step functions. For a
nonzero real analytic function it counts the distinct zeros at which
the sign changes.

Let $X\to\infty$, write $L=\log X$ and fix $0<c<d$. A scale
$T=T(X)$ is \emph{admissible} if it is chosen in advance and
\begin{equation}\label{eq:range}
 T\longrightarrow\infty,\qquad T\le \frac{L}{(\log L)^2}.
\end{equation}
We use the intervals
\[
 I_T=(e^{-dT},e^{-cT}),\qquad J_T=(e^{cT},e^{dT}).
\]
Their widths in the coordinates $\log(-\log x)$ and $\log\log y$,
respectively, are both $\log(d/c)$.

\begin{theorem}\label{thm:cusp}
Let $P$ be uniform among primes in $(X,2X]$, optionally restricted to
any fixed reduced residue class modulo a fixed integer. For every
admissible $T$,
\[
 \inf_{0\ne f\in\Space}\Sc_{I_T}(g_{f,P})\inprob+\infty .
\]
\end{theorem}

For each fixed integer $B$, the proportion of primes for which
\emph{some} nonzero $f$ has at most $B$ changes of sign tends to zero.
This includes all nonzero real projections of complex forms, obtained
by taking $\Re(e^{i\phi}a_f(n))$ coefficient by coefficient. The
exceptional set may depend on the choice of $T$. We give no rate of
divergence in a single interval.

\subsection{Character sums}
We also use a second sampling convention. Let $D$ be uniform among
fundamental discriminants with $X<|D|\le2X$, with either sign specified
if desired, and take $\chi(n)=(\frac Dn)$ of conductor $q=|D|$.
The prime sample retains the option of a fixed reduced residue class
throughout the paper. In this sample take $\chi=\chi_P$ and $q=P$. Put
\[
 S_\chi(y)=\sum_{n\le y}\chi(n),\qquad
 A_\chi(y)=\sum_{n\ge1}\chi(n)e^{-n/y}.
\]

\begin{theorem}\label{thm:char}
For either sample and every admissible $T$,
\[
 \inf_{(u,v)\in\R^2\setminus\{0\}}
       \Sc_{J_T}\bigl(u S_\chi+v A_\chi\bigr)\inprob+\infty .
\]
For $S_\chi$ alone one can restrict the sampling points to integers.
\end{theorem}

For the Fekete polynomial $F_\chi(t)=\sum_{n=1}^{q-1}\chi(n)t^n$,
periodicity gives
\begin{equation}\label{eq:fekete}
 A_\chi(y)=\frac{F_\chi(e^{-1/y})}{1-e^{-q/y}} .
\end{equation}
In particular the theorem locates sign-changing zeros of $F_\chi$
near $1$. The positive denominator in \eqref{eq:fekete} must be kept
when forming a linear combination with $S_\chi$.

\begin{corollary}\label{cor:wide}
Let $0<\alpha<\beta<1$ be fixed. In Theorem~\ref{thm:cusp} replace
$I_T$ by the interval
\[
 (\log P)^\alpha<-\log x<(\log P)^\beta .
\]
In Theorem~\ref{thm:char} replace $J_T$ by the interval
\[
 (\log q)^\alpha<\log y<(\log q)^\beta .
\]
The respective infima, divided by $\log\log P$ and $\log\log q$,
still tend to infinity in probability.
In particular, for either character sample, let $N_\chi^{\rm sc}(\alpha,\beta)$
count the distinct sign-changing zeros of $F_\chi(t)$ in
\[
 e^{-(\log q)^\beta}<1-t<e^{-(\log q)^\alpha}.
\]
Then $N_\chi^{\rm sc}(\alpha,\beta)/\log\log q\inprob+\infty$.
\end{corollary}

The factor of double logarithmic size comes from adding counts
on disjoint windows in Section~\ref{sec:return}.

\subsection{Related work}
Ghosh and Sarnak \cite{GS} and Matom\"aki \cite{Mat} obtained lower
bounds for the number of real zeros of holomorphic Hecke cusp forms
as the weight grows. Lester, Matom\"aki and Radziwi\l\l{}
\cite{LMR} studied zeros high in the cusp in this regime.
Das and Sarkar \cite[Theorem~1.1]{DS} allow an arbitrary fixed cusp
form with real coefficients and count sign changes in its sequence
of Fourier coefficients. Here we count changes of sign of the
twisted function on the imaginary axis. We fix the space before
sampling the prime and allow the form to depend on that prime.
Even among the dilates of a single newform, a linear combination may cancel
the leading term in the limiting process. This is why derivatives of
random distributions enter the proof.

Write $\log_j$ for the $j$-fold iterated logarithm.
Baker and Montgomery \cite[Corollary~2, p.~25]{BM} proved that
for each fixed $K$ the proportion of quadratic discriminants $D$
for which $F_D$ has at most $K$ strict sign changes in $(0,1)$
tends to zero. They proved the same assertion separately for prime
discriminants. Here $F_D$ denotes their Fekete polynomial associated
with the Kronecker symbol of $D$. Their prediction of order $\log_2|D|$
on p.~24 of \cite{BM} concerns sign changes of $L'_D$ on $(1/2,1)$.
For the number of real zeros of $F_\chi$ in $(0,1)$,
Conrey, Granville, Poonen and Soundararajan \cite{CGPS} suggested
the order $\log_2 q$ for primes. Klurman, Lamzouri and Munsch
\cite[Conjecture~1.1]{KLM} state this prediction for almost all
fundamental discriminants.

For positive fundamental discriminants $D$, Klurman, Lamzouri
and Munsch \cite[Theorem~1.2]{KLM} obtained a lower bound of order
$\log_2 D/\log_4 D$ for the number of zeros in the window above
with exponents $\alpha/100,\alpha$, where $0<\alpha<1/20$.
For fundamental discriminants of either sign, their
Theorem~1.4 gives, in
\[
  (\log q)^{\alpha/100}\le\log y\le(\log q)^\alpha,\qquad
  0<\alpha<1/20,
\]
lower bounds for the number of changes of sign of $S_\chi$ of orders
$\log_2 q/\log_4 q$ and $\log_2 q/\log_3 q$, with different quantitative
exceptional sets. For $|D|\le X$ the respective bounds for the
numbers of exceptions are
$O_A(X\exp(-(\log_3 X)^A))$ for each fixed $A\ge1$ and
$O(X\exp(-c_0\log_2 X/\log_3 X))$ for some $c_0>0$.
Corollary~\ref{cor:wide} gives larger counts in both comparisons,
with only qualitative exceptional sets. The discussion preceding
Remark~1.6 of \cite{KLM} suggests an extension to prime discriminants
assuming the absence of Landau--Siegel zeros. Our treatment of primes
is unconditional and separate, since an exceptional set of size
$o(X)$ may contain all prime discriminants.

Davidson \cite[Theorems 1.1 and 1.2]{Dav} proved for both samples that
the number of sign changes of $F_\chi$ on $(0,1)$, divided by
$\log\log q$, tends to infinity in probability. As Davidson observed,
this already contradicts the proposed upper bound.
Corollary~\ref{cor:wide} locates enough sign-changing zeros to
contradict it inside any one of the prescribed windows.
The global lower bound of
Davidson also transfers to the partial sums. This follows from Descartes' rule of
signs applied to
\[
 \frac{F_\chi(t)}{1-t}=\sum_{m=1}^{q-1} S_\chi(m)t^m .
\]
The rule does not locate the indices $m$ where the coefficients
change sign. Theorem~\ref{thm:char} prescribes the interval and
allows the two sums to be combined.

A related question concerns the real zeros of $L'(s,\chi_D)$.
For $D=8m$ with $m$ odd and squarefree, $X/2\le m\le X$,
Lamzouri and Nath \cite[Theorem~1.2]{LN} bounded their number on
$[1/2,1]$ by $O(\log_2 X\log_3 X)$ for almost all such $m$.
This estimate concerns the derivative and gives no corresponding
upper bound for the zeros of $F_\chi$.

Our limiting distributions build on Davidson's real white noise
model \cite[\S4]{Dav}. For independent Rademacher signs, Pouly
\cite[Lemma 3.1 and Proposition 3.2]{Pou} proved a polynomial moment
bound on a vertical line and a compact convergence theorem for
normalized Euler products. Appendix~\ref{sec:comparison} shows how
these two works already give a route to the individual sign
statements for $S_\chi$ and $A_\chi$ when $e^{dT}\le\delta\log X$
with fixed $0<\delta<1$. For $T=(\log X)^\alpha$, $0<\alpha<1$,
even the lower endpoint of $J_T$ exceeds every fixed power of
$\log X$. Our proof works directly with the arithmetic samples.
Sections~4--7 prove the criterion independently of both preprints.
Only Appendix~\ref{sec:comparison} uses results from them as inputs.

\subsection{Two difficulties in the proof}
To locate the signs we test the sums against smooth functions supported
inside the chosen interval in the variable $v=-(\log x)/T$. A finite
set of values of a Mellin transform does not control these tests.
We multiply a short Dirichlet polynomial by its truncated inverse
evaluated at a \emph{fixed real point}. The cancellation at each prime
gives a bound on the entire line of inversion. Fixing the point ensures
that the same change of coordinates works throughout the interval.

The second difficulty is the order of the quantifiers. A probability-one
statement for each linear combination need not hold simultaneously
for all combinations. In the limit, the coefficients for which a
combination is a signed measure on a given compact interval form a
linear subspace. We select one direction in this subspace using the
noise observed so far. Fresh noise on the next interval rules out
that direction almost surely. Each step lowers the dimension. A
finite number of steps suffices, even though the original family
of directions is uncountable.

Section~\ref{sec:criterion} gives a common criterion and
Section~\ref{sec:applications} verifies it in the two applications.
Sections~\ref{sec:arith} and \ref{sec:limit} prove the vertical-line
estimate and convergence of the local tests. The dimension argument
is in Section~\ref{sec:random}. Section~\ref{sec:return} returns to the
arithmetic sums and proves Corollary~\ref{cor:wide}.

\section{A criterion for simultaneous sign changes}\label{sec:criterion}

We separate the hypotheses on the arithmetic coefficients from those
on the weights. This allows one arithmetic input to be used with
several weights, even when their first Mellin coefficients coincide.

\subsection{Arithmetic data}
Let $\lambda_1,\ldots,\lambda_m$ be a fixed finite family of complex
multiplicative functions with $\lambda_j(1)=1$. Designate each index
as real or complex, requiring real coefficients at a real index.
Suppose that, as formal power series at every prime $p$,
\begin{equation}\label{eq:euler}
 \log\left(\sum_{\ell\ge0}\lambda_j(p^\ell)u^\ell\right)
    =\sum_{\ell\ge1} b_j(p,\ell)\frac{u^\ell}{\ell},
 \qquad |b_j(p,\ell)|\le H
\end{equation}
for a fixed positive integer $H$. Write $b_j(p)=b_j(p,1)$.
For functions defined on $\Re w>0$ write $A\simeq B$ if $A-B$
extends holomorphically to a neighborhood of $0$. We assume
\begin{equation}\label{eq:orth}
 \begin{aligned}
 \sum_p\frac{b_i(p)\overline{b_j(p)}}{p^{1+w}}
     &\simeq\delta_{ij}\log(1/w),\\
 \sum_p\frac{b_i(p)b_j(p)}{p^{1+w}}
     &\simeq\delta_{ij}\1_{\{j\ \mathrm{real}\}}\log(1/w),\\
 \sum_p\frac{b_j(p,2)}{p^{1+w}}
     &\simeq\kappa_j\log(1/w),\qquad \kappa_j\in\R .
 \end{aligned}
\end{equation}
All logarithms on the right half-plane are real on the positive axis.
The first two relations govern the joint Gaussian limit. The third
gives a deterministic power of the Laplace variable.

\subsection{Weights}
For each $j$ take a nonzero finite-dimensional real space $\K_j$
of real, locally bounded, piecewise continuous functions on $(0,\infty)$.
We identify functions equal almost everywhere and choose representatives
linearly by fixing a basis. We require
\begin{equation}\label{eq:kern}
 K(y)=K_0+O(y^\eps)\quad(y\downarrow0),\qquad
 K(y)\ll_A y^{-A}\quad(y\to\infty)
\end{equation}
for some $\eps>0$ and every $A>0$. Here $K_0$ may depend on $K$.
The Mellin transform
\[
 \MM K(s)=\int_0^\infty K(y)y^{s-1}\dd y
\]
is defined for $\Re s>0$. Subtracting $K_0\1_{(0,1]}$ continues it
past zero with at most a simple pole there. Define
\begin{equation}\label{eq:theta}
 q_j=\min_{0\ne K\in\K_j}\ord_{s=0}\MM K(s),\qquad
 \theta_j=q_j-\kappa_j/2 .
\end{equation}
A simple pole has order $-1$. The minimum is finite by uniqueness
of the Mellin transform.

For $\chi$ from either sample let
\begin{equation}\label{eq:U}
 U_{j,K,\chi}(x)=\sum_{n\ge1}
      \frac{\lambda_j(n)\chi(n)}{\sqrt n}K(nx).
\end{equation}
These series converge absolutely. Indeed, \eqref{eq:euler} bounds
$|\lambda_j(n)|$ by the $H$-fold divisor function $d_H(n)$, by
majorizing the exponential series at $p$ by $(1-u)^{-H}$.
Using any fixed real basis of each $\K_j$, form a real vector
$\U_\chi(x)$ from the values in \eqref{eq:U}, taking the real and
imaginary parts separately for a complex index. Denote its dimension
by $D_*$.

\begin{theorem}[Sign transfer]\label{thm:transfer}
Suppose that \eqref{eq:euler}--\eqref{eq:kern} hold and that
\begin{equation}\label{eq:threshold}
                  \theta_j\ge-1/2\qquad(1\le j\le m).
\end{equation}
With all arithmetic data and kernel spaces fixed, for either sample
and every admissible $T$,
\begin{equation}\label{eq:one}
 \inf_{0\ne u\in\R^{D_*}}\Sc_{I_T}(u\cdot\U_\chi)
       \inprob+\infty .
\end{equation}
If $T_-\to\infty$, $T_+\le L/(\log L)^2$ and $T_+/T_-\to\infty$,
then
\begin{equation}\label{eq:many}
 \frac{\displaystyle\inf_{0\ne u\in\R^{D_*}}
  \Sc_{(e^{-T_+},e^{-T_-})}(u\cdot\U_\chi)}
      {\log(T_+/T_-)}\inprob+\infty .
\end{equation}
\end{theorem}

The threshold $\theta_j\ge-1/2$ enters in Lemma~\ref{lem:L2}.
Below it, the negative drift $(\theta_j+1/2)\log r$ in
$\log|\sqrt r\,\mathcal R_{j,b}(r)|$ dominates the centered Gaussian
term. Its variance is $O_b(\log r)$ by splitting the variance integral
at $1/r$ and using $|e^{-rt}-e^{-t}|\le\min(rt,1)$ for $r>1$.
Thus the probability of a positive logarithm would tend to zero,
and the contradiction in that lemma would fail. We do not claim
that the threshold is necessary.

The infimum is over coefficient vectors. Thus even a linear
dependence among the functions on the interval would cause
\eqref{eq:one} to fail for that sample. Both assertions are unchanged
by any invertible real matrix acting on $\U_\chi$ that may depend on
the sample but is constant in $x$. They are also unchanged by a
common positive factor depending on $x$.

\subsection{Cancellations between weights}\label{sec:basis}
For each $j$ we can choose a basis $K_{j,l}$ with
\begin{equation}\label{eq:orders}
 \MM K_{j,l}(s)=s^{q_{j,l}}(1+O(s)),\qquad
 q_j=q_{j,1}<\cdots<q_{j,\dim\K_j}.
\end{equation}
Choose a kernel of minimal order, normalize its leading coefficient
to one, and continue in the kernel of that coefficient functional.
Each step lowers the dimension by one. No nonzero kernel has every
Laurent coefficient zero, since its transform would then vanish
in the whole right half-plane.

For instance, if $K_h(y)=(hy)^{k/2}e^{-hy}$, then
\[
 \MM(K_1-K_2)(s)=(1-2^{-s})\Gamma(k/2+s).
\]
The two individual transforms have order zero and their difference
has order one. In the limit the latter kernel produces the
\emph{derivative} of the distribution associated with the first.
Treating the two dilates as independent would miss this cancellation.

\section{Applications of the criterion}\label{sec:applications}

\subsection{Newforms and their dilates}
Let $f_j$ run through the normalized newforms of weight $k$ and
levels $N_j\mid N$, keeping one representative of each pair conjugate
under coefficientwise complex conjugation. Denote the nebentypus by
$\omega_j$ and put
\[
 \lambda_j(n)=a_{f_j}(n)n^{-(k-1)/2}.
\]
Use a real index exactly when all the coefficients are real.

\begin{lemma}\label{lem:inputs}
These functions satisfy \eqref{eq:euler} with $H=2$ and
\eqref{eq:orth} with
\[
 \kappa_j=\1_{\{j\ \mathrm{real}\}}-2\1_{\{\omega_j\ \mathrm{principal}\}} .
\]
\end{lemma}

\begin{proof}
Each $f_j$ is a simultaneous Hecke eigenform, including at primes
dividing its level \cite[Theorem~4.6.13(1)]{Miy}. Its Euler product
\cite[Theorem~4.5.16]{Miy} gives multiplicativity. At $p\nmid N_j$
the normalized local generating function is
$(1-\alpha_p u)^{-1}(1-\beta_p u)^{-1}$, where
$\alpha_p\beta_p=\omega_j(p)$ and
$|\alpha_p|=|\beta_p|=1$ by Deligne \cite[Th\'eor\`eme 8.2]{Del}.
Thus $b_j(p,\ell)=\alpha_p^\ell+\beta_p^\ell$.
At $p\mid N_j$ the local generating function is
$(1-\lambda_j(p)u)^{-1}$. In the three cases of
\cite[Theorem~4.6.17]{Miy}, $|\lambda_j(p)|$ is respectively
$1$, $p^{-1/2}$ or $0$. Thus \eqref{eq:euler} holds at every prime.

Let $\pi_j$ be the unitarily normalized cuspidal representation of
$\mathrm{GL}_2$ attached to $f_j$. The Rankin--Selberg product
$L(s,\pi_i\times\widetilde\pi_j)$ has a simple pole at $1$ when
$\pi_i\cong\pi_j$ and is holomorphic and nonzero there otherwise.
We use the same assertion with $\widetilde\pi_j$ replaced by $\pi_j$,
so the pole condition becomes $\pi_i\cong\widetilde\pi_j$.
We use the arXiv numbering for \cite{Bru} and \cite{ST}.
Our central characters have finite order, so Brumley's normalization
applies. He gives the pole criterion in \cite[p.~2]{Bru} and states
that the completed function has a simple pole in the polar case
\cite[p.~6, after (6) and (7)]{Bru}.
By \cite[(2.2), (2.4) and (2.6)]{ST} each archimedean parameter
satisfies $\Re\mu\ge-7/32$. Thus the gamma factors are holomorphic
and nonzero at $1$, and the finite part has the same order there.
In the holomorphic case, \cite[Theorem~5]{Bru} at $t=0$ gives
nonvanishing. By \cite[(2.2) and (2.6)]{ST} each finite local
parameter has modulus at most $p^{7/32}<p$, even at ramified primes.
Removing the factors at $p\mid N$ therefore preserves the order at $1$.

At $p\nmid N$ passage to the contragredient conjugates the local
parameters \cite[p.~5]{Bru}. Coefficientwise conjugation preserves
primitivity \cite[Theorem~4.6.15(2)]{Miy}. Isomorphic representations
give equal Euler factors at every $p\nmid N$, hence equal Fourier
coefficients for all $n$ coprime to $N$. This determines the normalized
primitive form, even across levels \cite[Theorems 4.6.13(1) and 4.6.19]{Miy}.
By our choice of representatives the first pole occurs exactly for
$i=j$, and the second exactly for $i=j$ with $j$ real.
By \cite[(2.3)]{ST} the prime terms in the logarithms at $s=1+w$
are those in the first two sums of \eqref{eq:orth} away from $N$.
The sum over higher prime powers converges normally for $|w|<1/4$,
since its contribution at each good prime is $O(p^{-3/2})$. A simple pole contributes $\log(1/w)$ up to a
holomorphic term, and the omitted primes contribute only holomorphic
terms. This proves the first two relations.
Finally, for $p\nmid N$,
\[
 b_j(p,2)=b_j(p)^2-2\omega_j(p).
\]
The second relation in \eqref{eq:orth} and the behavior of
$L(s,\omega_j)$ at $1$ give the claimed $\kappa_j$.
\end{proof}

\begin{proof}[Deduction of Theorem~\ref{thm:cusp} from Theorem~\ref{thm:transfer}]
Restore the conjugates omitted above. The forms $f_j(hz)$,
$h\mid N/N_j$, then give a complex basis by the Atkin--Lehner--Li
decomposition \cite[Theorem 9.4, (9.2.2)]{Stein} and
\cite[Theorem~4.6.13(2)]{Miy} in each character space.
A real basis of $\Space$ is obtained by retaining the real
forms and taking the coefficientwise real and imaginary parts for
each conjugate pair.

Write $m_0=k/2$. For an oldform, direct substitution gives
\begin{equation}\label{eq:old}
 x^{m_0}g_{f_j(h\,\cdot),P}(x)
   =\chi_P(h)h^{-m_0}U_{j,K_h,\chi_P}(x),
 \qquad K_h(y)=(hy)^{m_0}e^{-hy}.
\end{equation}
Here the definition of $g$ extends complex linearly.
The kernels for distinct $h$ are linearly independent, since in a
relation the smallest exponential decay rate can be isolated by
letting $y\to\infty$. Their Mellin transforms are
$h^{-s}\Gamma(m_0+s)$, so $q_j=0$ and $\theta_j\ge-1/2$
by Lemma~\ref{lem:inputs}. For all large $X$, every $\chi_P(h)$
is nonzero. The changes of basis in \eqref{eq:old} are therefore
invertible, and $x^{m_0}$ is common to every coordinate.
Apply \eqref{eq:one}.
\end{proof}

For $s_0$ distinct dilates the orders in \eqref{eq:orders} are
exactly $0,\ldots,s_0-1$. After division by the common gamma factor,
the first $s_0$ Taylor coefficients form the matrix
$((-\log h)^r/r!)_{0\le r<s_0,h}$, whose determinant is nonzero
by the Vandermonde formula.

\begin{remark}\label{rem:coprime}
The same application holds for fundamental discriminants restricted
by $(D,N)=1$. This subfamily has positive relative density, as is seen
by counting squarefree $D\equiv1\bmod 4N$ of either sign. Without
this restriction an oldform $f_j(hz)$ with $(h,D)>1$ is annihilated
by the coefficient twist. The obstruction concerns the oldforms,
not the general criterion with fixed kernels.
\end{remark}

\subsection{Iterated integrals}
With trivial nebentypus each normalized newform is real. Indeed
its Fourier coefficients at indices coprime to its level are real
by \cite[p.~165, equation (4.6.17)]{Miy}, so it equals its conjugate
by \cite[Theorem~4.6.19]{Miy}. In this case we can include
all iterated integrals up to the central exponent in one assertion. Write
$\mathcal I g(x)=\int_x^\infty g(t)\dd t$, with $\mathcal I^0 g=g$,
and let $\mathcal B$ be a real basis of the real-coefficient subspace
of $S_k(\Gamma_0(N))$, assumed nonzero. As above, $m_0=k/2$.

\begin{corollary}\label{cor:integrals}
The conclusions \eqref{eq:one} and \eqref{eq:many} hold in the
prime sample for the vector
\[
 \bigl(x^{m_0-r}\mathcal I^r g_{f,P}(x)\bigr)_{
                    f\in\mathcal B,\ 0\le r\le m_0}.
\]
\end{corollary}

\begin{proof}
Use the oldform basis with trivial nebentypus. Termwise integration
gives \eqref{eq:old} with the left side replaced by
$x^{m_0-r}\mathcal I^r g_{f_j(h\,\cdot),P}$ and kernel
$(hy)^{m_0-r}e^{-hy}$ on the right. The outside factor
$\chi_P(h)h^{-m_0}$ is unchanged. For each $h$ the polynomials have
distinct degrees, and distinct $h$ have different exponential decay
rates. The whole kernel family is thus independent. The minimum order
is $-1$ from $r=m_0$. Since $\kappa_j=-1$, equality holds in
\eqref{eq:threshold}.
\end{proof}

For a fixed $r$ the common factor $x^{m_0-r}$ can be removed.
When combining different $r$ the statement retains their respective
factors.

\subsection{Sharp and smooth sums}
\begin{proof}[Deduction of Theorem~\ref{thm:char} from Theorem~\ref{thm:transfer}]
Take one real index with $\lambda(n)=1$. Then $b(p,\ell)=1$,
and the logarithm of $\zeta(1+w)$ gives \eqref{eq:orth} with
$\kappa=1$. Use the kernels
\[
 K_1(t)=\sqrt t\,\1_{(0,1]}(t),\qquad K_2(t)=\sqrt t\,e^{-t}.
\]
They have Mellin transforms $(s+1/2)^{-1}$ and $\Gamma(s+1/2)$.
The minimum order is zero, so $\theta=-1/2$. At $x=1/y$ the vector
in \eqref{eq:U} is $y^{-1/2}(S_\chi(y),A_\chi(y))$.
Inversion of the interval reverses the ordering and preserves the
count. For $S_\chi$ alone apply the assertion with
$c<c'<d'<d$ and replace each sampling point by its integer part.
For large $T$ these integers are in $J_T$, and opposite signs force
successive integers to be distinct.
\end{proof}

For a newform, the weight $K_1$ similarly gives
$y^{-1/2}\sum_{n\le y}\lambda_j(n)\chi(n)$, and it can be used
together with the smooth weights in \eqref{eq:old}. The jump at $1$
keeps this new kernel independent of their span.

One can also adjoin the index $\lambda=1$ to the newform indices.
The cross sums in \eqref{eq:orth} are holomorphic at zero by the
regularity and nonvanishing at $1$ of the standard $L$-functions
of the $\pi_j$ and their contragredients. This is the
$\mathrm{GL}_2\times\mathrm{GL}_1$ case of the same argument as
in Lemma~\ref{lem:inputs}. For example, in the prime sample the
coordinates $x^{k/2}g_{f,P}(x)$ for a real basis of $\Space$ can
be combined with both $\sqrt{x}S_{\chi_P}(1/x)$ and
$\sqrt{x}A_{\chi_P}(1/x)$.

Another single real input is $\lambda=\mu$, the M\"obius function, for which
$b(p,\ell)=-1$ and $\kappa=-1$. One cannot use $\mu$ and $1$ as
two distinct indices in \eqref{eq:orth}, since their first prime
coefficients are negatives of one another.

\section{Arithmetic averages and the vertical-line estimate}
\label{sec:arith}

\subsection{Two auxiliary probability measures}
For this section and the next, $D$ ranges over \emph{all} integers
with $X<|D|\le2X$. Put $\chi_D(n)=(\frac Dn)$ for $n\ge1$,
using the Kronecker symbol even when $D$ is not a discriminant.
We use only complete multiplicativity in $n$ and periodicity in $D$.
Including both signs of $D$ allows us to treat all odd primes at once.
By quadratic reciprocity the prime $P$ corresponds to
$D=(-1)^{(P-1)/2}P$.

\begin{lemma}\label{lem:sampling}
There are two probability measures on these integers, one for each
of the samples in Section~\ref{sec:intro}, with the following properties.
For every nonsquare $n\ge1$ and every prime $p$,
\begin{equation}\label{eq:avg}
 |\E\chi_D(n)|\ll n L X^{-9/10},\qquad
 \Prob(p\mid D)\le p^{-1}+O(LX^{-9/10}).
\end{equation}
The probability of any event in the corresponding original sample
is at most a fixed multiple of its probability under the auxiliary
measure. The multiple may depend on the fixed residue class.
\end{lemma}

\begin{proof}
For a nonsquare $n$, the function $D\mapsto\chi_D(n)$ has mean zero
over a period of length at most $8n$. Indeed, a prime with odd
exponent contributes a nonprincipal quadratic character. At $2$
one uses the character modulo $8$ for an odd exponent and the
oddness indicator for a positive even exponent. The odd prime
factors use their respective prime moduli. The Chinese remainder
theorem gives the assertion, also on a progression with step
coprime to $n$. If the step is $h$ and we sum over multiples of $h$
with $(h,n)>1$, all terms vanish.

For fundamental discriminants use the uniform measure on all the
integers in question. The errors in \eqref{eq:avg} are then
$O(n/X)$ and $O(1/X)$. Each sign of fundamental discriminant
accounts for $\gg X$ integers. It suffices to count squarefree
integers congruent to $1\bmod 4$ in the relevant signed interval.
For later use, for any fixed $M$ the count of squarefree integers
congruent to $1\bmod M$ in either such interval is
\[
 \frac{X}{M}\prod_{p\nmid M}(1-p^{-2})+O_M(\sqrt X),
\]
by expanding $\mu^2(|D|)=\sum_{r^2\mid D}\mu(r)$.

For primes we use an upper-bound sieve. Let $Z=X^{1/40}$ and put
\[
 G=\sum_{r\le Z}\frac{\mu^2(r)}{\varphi(r)},\qquad
 y_r=\frac{\mu(r)}{G\varphi(r)}\1_{\{r\le Z\}},\qquad
 \ell_b=b\sum_{b\mid r}\mu(r/b)y_r.
\]
Then $\ell_1=1$ and $\ell_b$ is supported on squarefree $b\le Z$.
For such $b$ put $G_b(u)=\sum_{m\le u,\,(m,b)=1}\mu^2(m)/\varphi(m)$.
Substitution gives $|\ell_b|=bG_b(Z/b)/(\varphi(b)G)\le1$.
Indeed, restricting $G$ to $r=em$ with $e\mid b$, $(m,b)=1$ and
$m\le Z/b$ counts each such $r$ once and gives
\[
 G\ge G_b(Z/b)\sum_{e\mid b}\frac{1}{\varphi(e)}
   =\frac b{\varphi(b)}G_b(Z/b).
\]
The squarefree count above and partial summation
give $G\gg \log Z$. Use the nonnegative weight
\[
 W(D)=\left(\sum_{b\mid D}\ell_b\right)^2 .
\]
M\"obius inversion gives $y_r=\sum_{r\mid b}\ell_b/b$.
Writing $[b,c]$ for the least common multiple and expanding
$(b,c)=\sum_{r\mid b,\,r\mid c}\varphi(r)$, we obtain
\begin{equation}\label{eq:sieve}
 \begin{aligned}
 S_W:=\sum_{X<|D|\le2X} W(D)
 &=2X\sum_{b,c}\frac{\ell_b\ell_c}{[b,c]}+O(Z^2)\\
 &=2X\sum_r\varphi(r)y_r^2+O(Z^2)
   =\frac{2X}{G}+O(Z^2).
 \end{aligned}
\end{equation}
The error uses $(\sum_b|\ell_b|)^2\ll Z^2$.
This choice of $Z$ gives $Z^2=X^{1/20}$. Each signed prime in the
sample has weight one, so the prime number theorem in fixed
progressions and \eqref{eq:sieve} give $S_W\asymp X/L$. Thus
$W/S_W$ has the required domination property. For a nonsquare $n$,
expansion of $W$ and the period argument on multiples of $[b,c]$
give a numerator $O(nZ^2)$.

It remains to check the cost of a missing prime factor. On $p\mid D$
combine $\ell_b$ and $\ell_{pb}$ for $p\nmid b$. In the quadratic
form in \eqref{eq:sieve}, the transformed variable for $p\nmid r$
becomes
\[
 \sum_{\substack{r\mid b\\p\nmid b}}
       \frac{\ell_b+\ell_{pb}}{b}
   =y_r-y_{pr}+p y_{pr}=y_r+(p-1)y_{pr}.
\]
It vanishes when $pr\le Z$ and equals $y_r$ otherwise.
The main term gains the additional factor $1/p$ from counting
multiples of $p[b,c]$ with $p\nmid bc$. Since
$\sum_{p\nmid b}|\ell_b+\ell_{pb}|\le\sum_b|\ell_b|\le Z$, we have
$\sum_{D:\,p\mid D} W(D)\le 2X/(pG)+O(Z^2)$ on our range.
Division by $S_W$ proves \eqref{eq:avg}, even with $X^{-19/20}$
in place of $X^{-9/10}$ for the prime sample.
\end{proof}

All expectations and probability limits up to the return to the
arithmetic samples are under either auxiliary measure unless a
Gaussian law is specified. Only events of probability tending to
zero will be transferred by Lemma~\ref{lem:sampling}.

\subsection{A preliminary mean square estimate}
We use $C$ for constants that can change from line to line and
depend on the fixed data. The following coarse bound suffices for
truncation errors.

\begin{lemma}\label{lem:coarse}
Let $J\ge1$ be a fixed integer, $V\le X^{1/20}$ and
$|c_n|\le A d_J(n)n^{-1/2}$. Then
\begin{equation}\label{eq:coarse}
 \E\left|\sum_{n\le V}c_n\chi_D(n)\right|^2
 \ll_J A^2 L^{C_J}.
\end{equation}
The contribution of pairs with nonsquare product is at most
$O_J(A^2 X^{-9/10} V^3 L^{2J+1})$ in absolute value.
\end{lemma}

\begin{proof}
For the nonsquare products use \eqref{eq:avg} and
$\sum_{n\le V}d_J(n)/n\le(1+\log V)^J$. For the others,
$|\chi_D(n)|\le1$ gives the upper bound
\[
 A^2\prod_{p\le V}
  \sum_{\substack{r,s\ge0\\r+s\ \mathrm{even}}}
    \frac{d_J(p^r)d_J(p^s)}{p^{(r+s)/2}} .
\]
Since $d_J(p^r)=\binom{J+r-1}{r}$, each factor is $1+O_J(1/p)$.
Mertens' estimate proves the result.
\end{proof}

Set
\begin{equation}\label{eq:params}
 a=T^{-1},\qquad Y=\exp\bigl(L/\sqrt{\log L}\bigr).
\end{equation}
The choice serves two purposes. For every fixed $r>0$,
$Y^r=X^{o(1)}$, allowing moment expansions of any fixed order.
At the same time \eqref{eq:range} gives
\begin{equation}\label{eq:gap}
 a\log Y\ge(\log L)^{3/2},
 \qquad L^C Y^{-a}=o(L^{-K})
\end{equation}
for all fixed $C,K>0$. This pays for the powers of $L$ in
Lemma~\ref{lem:coarse}, even when $T$ is at the upper endpoint.

\subsection{A fixed real normalization}
For a single index omit $j$, and let $\rho$ be the Dirichlet inverse
of $\lambda$. Expanding the exponential of the negative of
\eqref{eq:euler} shows that $|\rho(n)|\le d_H(n)$ as well. Put
\[
 D_\lambda(s)=\sum_{n\le Y}\frac{\lambda(n)\chi_D(n)}{n^{1/2+s}},
 \qquad B_\lambda(s)=\sum_{n\le Y}\frac{\rho(n)\chi_D(n)}{n^{1/2+s}}.
\]
We suppress the sample in this notation. For $z=1+it$ write
\begin{equation}\label{eq:R}
 R_\lambda(z)=D_\lambda(az)B_\lambda(a).
\end{equation}
Keeping $B_\lambda(a)$ fixed as $t$ varies is what allows us to
invert the transform in Section~\ref{sec:limit}.

\begin{proposition}\label{prop:line}
For some $C$ depending only on the fixed data and all sufficiently
large $X$,
\begin{equation}\label{eq:vertical}
        \E |R_\lambda(1+it)|^2\ll (2+|t|)^C
                   \qquad(t\in\R).
\end{equation}
The implied constant is independent of $X,T,t$.
\end{proposition}

\begin{proof}
In the product \eqref{eq:R} the coefficients with $Y<n\le Y^2$
are bounded, before multiplication by $\chi_D(n)$, by
$Y^{-a}d_{2H}(n)n^{-1/2}$. Their mean square contribution is
$o(1)$ uniformly in $t$ by \eqref{eq:coarse} and \eqref{eq:gap}.
Here $Y^2\le X^{1/20}$ for all sufficiently large $X$.
It suffices by the triangle inequality in $L^2$ to bound the sum
up to $Y$.

For $n\le Y$ the coefficient of $\chi_D(n)n^{-1/2-a}$ is the
full Dirichlet convolution
\[
 c_t(n)=\sum_{uv=n}\lambda(u)u^{-iat}\rho(v).
\]
In particular $|c_t(n)|\le d_{2H}(n)$, so the nonsquare products
in its second moment contribute $o(1)$ by Lemma~\ref{lem:coarse}.
For the square products we exploit the cancellation at $t=0$.
Write $\xi=p^{-iat}$ and $u_p=\min(1,a|t|\log p)$. For $r\ge1$,
\begin{equation}\label{eq:ct}
 c_t(p^r)=\sum_{s=1}^r\lambda(p^s)\rho(p^{r-s})(\xi^s-1),
 \qquad |c_t(p^r)|\le 2r\,d_{2H}(p^r)u_p .
\end{equation}
The absolute Euler product majorizing the square products has
local factor
\[
 1+\frac{2|c_t(p^2)|+|c_t(p)|^2}{p^{1+2a}}+O_H(p^{-2}).
\]
Indeed the pairs of total exponent two are $(2,0),(0,2),(1,1)$.
Those of total exponent at least four have the indicated sum by
the polynomial growth of $d_{2H}(p^r)$ in $r$. In particular
\[
 c_t(p^2)=\lambda(p^2)(\xi^2-1)-\lambda(p)^2(\xi-1).
\]
The two cross terms therefore cost $O_H(u_p)$ in the numerator,
whereas $|c_t(p)|^2$ costs $O_H(u_p^2)$.

By \eqref{eq:ct} it remains to show that
\begin{equation}\label{eq:primebound}
 \sum_p \frac{u_p}{p^{1+2a}}\ll 1+\log(2+|t|).
\end{equation}
Write $B=1/(a\max(1,|t|))$. For $\log p\le B$ the sum is
$O(a|t|B)$ by $\sum_{p\le x}(\log p)/p\ll\log x$.
For $B<\log p\le 1/a$, Mertens' estimate bounds the sum by
$O(1+\log((1/a)/B))$, also when $B<\log 2$.
For $2^r/a<\log p\le 2^{r+1}/a$, $r\ge0$, it is
$O(\exp(-2^{r+1}))$. This proves \eqref{eq:primebound}.
Exponentiating the bound for the logarithm of the product proves
\eqref{eq:vertical}.
\end{proof}

\section{From Euler coefficients to local tests}\label{sec:limit}

\subsection{Convergence on bounded parts of the line}
Let $W_j$ be independent white noises on $(0,\infty)$ with Lebesgue
control measure. Use standard real white noise for a real index and
$(W_j^{(1)}+iW_j^{(2)})/\sqrt2$ for a complex index, with all real
noises independent. Define
\begin{equation}\label{eq:G}
 \GG_j(z)=\int_0^\infty (e^{-zu}-e^{-u})\frac{\dd W_j(u)}{\sqrt u},
 \qquad \Re z>0 .
\end{equation}
We take the analytic version of this process, whose construction is
given below. Write $R_j$ for $R_{\lambda_j}$ in \eqref{eq:R}.

\begin{proposition}\label{prop:compact}
On each segment $z=1+it$, $|t|\le R$ with $R$ fixed, we have joint
convergence in law in the uniform topology
\begin{equation}\label{eq:limitR}
       (R_j(z))_{j=1}^m\indist
       \bigl(z^{-\kappa_j/2}\exp\GG_j(z)\bigr)_{j=1}^m .
\end{equation}
Moreover, with probability tending to one, every $B_{\lambda_j}(a)$
is nonzero.
\end{proposition}

\begin{proof}
\emph{The logarithmic derivative.}
Suppress $j$ and write
\[
 Q_\lambda(s)=-\sum_{p^\ell\le Y}
     \frac{b(p,\ell)\chi_D(p)^\ell\log p}{p^{\ell(1/2+s)}} .
\]
The coefficients through $Y$ in both
$D_\lambda B_\lambda-1$ and $D_\lambda'-D_\lambda Q_\lambda$
vanish identically. For the second identity, differentiate
\eqref{eq:euler} formally with respect to $s$ after substituting
$u=\chi_D(p)p^{-1/2-s}$. The derivative of $p^{-\ell s}$
cancels the denominator $\ell$.

On $s=a(1+it)$ the remaining coefficients are supported on
$Y<n\le Y^2$. After removing $\chi_D(n)$ they are bounded by
$O_H(L^2 Y^{-a} d_{2H+1}(n)n^{-1/2})$, also after one derivative
in $t$. Indeed $Q_\lambda$ contributes at most $H\log Y$ to
each prime-power coefficient apart from the decay factor, and
differentiating in $t$ costs at most $2a\log Y$. For a differentiable
function on $[-R,R]$,
\[
 \sup_{|t|\le R}|F(t)|^2
 \le 2|F(0)|^2+ 2R\int_{-R}^R |F'(t)|^2\dd t .
\]
Apply this inequality, Lemma~\ref{lem:coarse} and \eqref{eq:gap}.
For each fixed $K>0$, with probability $1-o(1)$, uniformly on
the segment,
\begin{equation}\label{eq:inverse}
 \begin{aligned}
 D_\lambda(az) B_\lambda(az)&=1+O(L^{-K}),\\
 D'_\lambda(az)-D_\lambda(az)Q_\lambda(az)&=O(L^{-K}).
 \end{aligned}
\end{equation}
The same mean square argument applied to $B_\lambda(az)$ alone
gives $\sup |B_\lambda(az)|\le L^{C_0}$ with probability $1-o(1)$
for a sufficiently large fixed $C_0$.

Thus $D_\lambda$ has no zero on this segment in the $s$-plane and
$|1/D_\lambda(az)|\le2 L^{C_0}$ on the indicated event. Take
$K>C_0+2$ and integrate $D'_\lambda/D_\lambda$ from $a$ to $az$.
Exponentiating the integral gives
\begin{equation}\label{eq:logratio}
 R_\lambda(z)=D_\lambda(a)B_\lambda(a)
 \exp\left\{\sum_{p^\ell\le Y}
 \frac{b(p,\ell)\chi_D(p)^\ell}{\ell p^{\ell/2}}
       (p^{-\ell az}-p^{-\ell a})+o_{\Prob}(1)\right\},
\end{equation}
where the error is uniform. This uses the moving inverse in
\eqref{eq:inverse} only to justify division. The normalizing factor
in \eqref{eq:R} remains fixed.

\emph{Primes.}
For the terms $\ell=1$ put
\[
 h_p(z)=p^{-1/2}(p^{-az}-p^{-a}),\qquad
 G_{j,X}(z)=\sum_{p\le Y}b_j(p)h_p(z)\chi_D(p).
\]
We first compute the limiting inner products of the coefficient
vectors. For $z,w$ on the segment, \eqref{eq:orth} gives
\begin{equation}\label{eq:cov}
 \sum_{p\le Y} b_i(p)\overline{b_j(p)}h_p(z)\overline{h_p(w)}
 \longrightarrow\delta_{ij}
 \int_0^\infty(e^{-zu}-e^{-u})(e^{-\bar w u}-e^{-u})
                  \frac{\dd u}{u}.
\end{equation}
Indeed, the omitted tail is $O_H(Y^{-2a}/a)=o(1)$. The four
arguments of the first sum in \eqref{eq:orth} are
$a(z+\bar w),a(z+1),a(1+\bar w),2a$ with signs $+,-,-,+$.
The holomorphic remainders cancel up to $o(1)$. The logarithms yield
\[
 \log(z+1)+\log(1+\bar w)-\log(z+\bar w)-\log 2,
\]
which is the integral in \eqref{eq:cov}. The analogous product without
conjugation replaces $\bar w$ by $w$ and introduces
$\1_{\{j\ \mathrm{real}\}}$. These two calculations give precisely
the real covariances of \eqref{eq:G}.

To justify the Gaussian limit, take any real linear combination of
the real and imaginary parts at finitely many nodes. It has the form
$\sum_{p\le Y}v_p\chi_D(p)$, with real coefficients satisfying
\[
 \max_p|v_p|\ll_R a,\qquad \sum_{p\le Y} v_p^2\longrightarrow\sigma^2
\]
for the corresponding Gaussian variance $\sigma^2$. The first
bound follows from $|h_p(z)|\le R a(\log p)/\sqrt p$, with constants
also depending on the fixed combination. For each fixed moment of
order $r$, terms of nonsquare product have total absolute contribution
\[
 \ll L X^{-9/10}\left(\sum_{p\le Y}p|v_p|\right)^r
       \ll X^{-9/10+o(1)} .
\]
In the remaining terms, primes occur with even
multiplicity. Terms with a multiplicity at least four are negligible
since $\sum v_p^4=o(1)$ and $\sum v_p^2=O(1)$.
For a product of distinct pairs the expectation differs from one
only through the event that one of their primes divides $D$.
By \eqref{eq:avg}, summing this error costs at most a constant
depending on $r$ and the combination times
\[
 \sum_{p\le Y}v_p^2(p^{-1}+O(LX^{-9/10}))=o(1).
\]
For the first term split at a fixed large prime and use
$\max |v_p|\to0$. The pairings now give the Gaussian moments, also
when $\sigma=0$. Gaussian moment determinacy and the Cram\'er--Wold
criterion give joint convergence at the nodes.

For tightness, differentiate in $t$. In the second moment the
off-diagonal terms again contribute $o(1)$ uniformly, and the
diagonal is bounded by
\[
 H^2 a^2\sum_p(\log p)^2p^{-1-2a}\ll_H 1
\]
by partial summation from $\sum_{p\le u}(\log p)/p\ll\log u$.
The integral of the squared derivative on $[-R,R]$ is therefore
bounded in probability. Cauchy--Schwarz gives a $1/2$-H\"older
bound with constant bounded in probability, and $G_{j,X}(1)=0$.
This proves tightness in the uniform topology.

\emph{Prime powers.}
In the $\ell=2$ terms of \eqref{eq:logratio}, replacing
$\chi_D(p)^2$ by one gives an error whose expected supremum is
\[
 \ll_R a\sum_{p\le\sqrt Y}\frac{\log p}{p}
                  (p^{-1}+O(LX^{-9/10}))=o(1).
\]
Extending the deterministic sum to all primes costs
$O_H(Y^{-a}/a)=o(1)$. The third relation of \eqref{eq:orth} gives
\[
 \frac12\sum_p\frac{b_j(p,2)}p(p^{-2az}-p^{-2a})
             =-\frac{\kappa_j}{2}\log z+o(1)
\]
uniformly. The terms with $\ell\ge3$ are
$O_R(a\sum_p\sum_{\ell\ge3}(\log p)p^{-\ell/2})=O_R(a)$. Combining these facts with
\eqref{eq:inverse} at $z=1$ and \eqref{eq:logratio} proves both
assertions.
\end{proof}

\subsection{The inverse transforms}\label{sec:inverse}
Write
\begin{equation}\label{eq:analytic}
       \mathcal R_j(z)=z^{\theta_j}\exp\GG_j(z),\qquad \Re z>0 .
\end{equation}
We recall the half-plane inversion argument of
\cite[\S4.1]{Dav}, including the growth condition needed for the
support assertion. A distribution on $\R$ supported in $[0,\infty)$
will be called causal.

\begin{lemma}\label{lem:inverse}
Almost surely each $\mathcal R_j$ is the Laplace transform of a
unique causal distribution $V_j$ such that $e^{-\eta v}V_j$ is
tempered for every $\eta>0$. The same holds with the integral in
\eqref{eq:G} restricted to $0<u<b$, for each fixed $b>0$.
\end{lemma}

\begin{proof}
The deterministic kernel in \eqref{eq:G} is holomorphic with values in
$L^2(0,\infty)$, with squared norm
$O_\eta(1+\log(2+|z|))$ for $\Re z\ge\eta>0$.
For $u\le1$ use $|e^{-zu}-e^{-u}|\le\min(2,|z-1|u)$,
and for $u>1$ use exponential decay. Taylor expansion on a disc
strictly inside the half-plane gives an analytic version of the
stochastic integral. Indeed the $L^2$ Cauchy estimates for the
Taylor coefficients and the white noise isometry give summable
expected absolute suprema of the series terms on each smaller disc.
A countable cover suffices.

Gaussian exponential moments give
$\E|\mathcal R_j(z)|^2\ll_\eta (2+|z|)^{C_\eta}$
on $\Re z\ge\eta$. Integrate this bound on $\Re z\ge\eta/2$ with
a sufficiently large negative power of $1+|z|$, using the exponent
for $\eta/2$. Fubini and the disc mean value inequality, with radius
$\eta/4$, give almost sure polynomial growth on $\Re z\ge\eta$.
Taking a countable sequence $\eta\downarrow0$ gives all required
half-planes. These arguments also apply to the truncated integrals.

For clarity, let $F$ be any holomorphic function with these growth
bounds. Fix $\eta>0$ and choose $m$ so that $F(z)/(1+z)^m$ is
$O_\eta((1+|z|)^{-3})$ on $\Re z\ge\eta$. Its inverse integral on
$\Re z=\eta$ defines a continuous function, bounded by a constant
times $e^{\eta v}$. Shifting the line to the right shows that this
function vanishes for $v<0$. Applying $(1+\partial_v)^m$ gives the
inverse distribution of $F$ for $\Re z>\eta$. Fourier uniqueness
after exponential damping makes these constructions agree as
$\eta\downarrow0$. If $e^{bz}F(z)$ satisfies the same growth
condition, translation shows that the inverse of $F$ is supported
in $[b,\infty)$. Products correspond to convolution, as one sees
by first convolving the continuous causal primitives just constructed
and then differentiating.
\end{proof}

\subsection{Local tests}
Take the adapted basis \eqref{eq:orders} and set
\[
 Z_{j,l,D}(v)=a^{-1-q_{j,l}} B_{\lambda_j}(a)
                   U_{j,K_{j,l},\chi_D}(e^{-v/a}).
\]
Write $\Zvec_D$ for the resulting real vector, splitting complex
coordinates as before. Let $\V$ be the real vector obtained in the
same way from
\begin{equation}\label{eq:V}
                       \partial_v^{\,q_{j,l}-q_j}V_j .
\end{equation}
All distribution pairings below are linear in the test function.

\begin{proposition}\label{prop:tests}
For every fixed finite family of real test functions
$\varphi\in\test((c,d))$, jointly over the family,
\begin{equation}\label{eq:tests}
              \pair{\Zvec_D}{\varphi}\indist\pair{\V}{\varphi}.
\end{equation}
\end{proposition}

\begin{proof}
On the support of the tests we may truncate the sums at $Y$.
Indeed $e^{d/a}\le Y^{1/2}$ eventually by \eqref{eq:gap}. For
$n>Y$ and $v\le d$, \eqref{eq:kern} bounds
$|K(ne^{-v/a})|$ by $O_A(Y^{A/2}n^{-A})$.
Since $d_H(n)\ll_H n$, $|B_{\lambda_j}(a)|\ll_H Y^2$
and the scaling factors are at most powers of $L$, the normalized
tail is $O_A(L^C Y^{7/2-A/2})=o(1)$ with $A=10$.

Write $Z^{\le Y}$ for the truncated coordinate. For $z=1+it$,
the substitution $y=ne^{-v/a}$ in each summand gives the exact
bilateral transform
\begin{equation}\label{eq:mellin}
 \int_{\R}e^{-zv} Z^{\le Y}_{j,l,D}(v)\dd v
    =a^{-q_{j,l}}\MM K_{j,l}(az)\, R_j(z).
\end{equation}
Here $e^{-zv}=n^{-az}y^{az}$ and the Jacobian contributes $a$.
The deterministic factor tends to $z^{q_{j,l}}$ uniformly on
compact segments by \eqref{eq:orders}. It grows at most polynomially
in $|t|$ uniformly in $a$. For small $|az|$ this follows from the
Laurent expansion. Elsewhere use
$|\MM K_{j,l}(az)|\ll1+a^{-1}$ and $|z|\gg a^{-1}$.
For $q=q_{j,l}\ge0$ we then have $a^{-q}\ll |z|^q$, so the
factor is $O((1+|z|)^{q+1})$. For $q_{j,l}=-1$ it is bounded.

With $\widehat h(t)=\int_{\R}h(v)e^{-itv}\dd v$, pair
\eqref{eq:mellin} with $\widehat{e^{(\cdot)}\varphi}(-t)/(2\pi)$
and integrate in $t$. This recovers the integral against $\varphi$,
including for a discontinuous kernel. By Proposition~\ref{prop:line}
and rapid decay of the Fourier transform, the expected absolute
contribution from $|t|>R$ tends to zero as $R\to\infty$, uniformly
for large $X$. On $|t|\le R$ apply Proposition~\ref{prop:compact}
and the continuous mapping theorem. The limiting tail has the same
property by the Gaussian moment estimate in Lemma~\ref{lem:inverse}.
The limiting transform of this coordinate is
\[
 z^{q_{j,l}-\kappa_j/2}\exp\GG_j(z)
      =z^{q_{j,l}-q_j}\mathcal R_j(z).
\]
Its inverse is \eqref{eq:V}, since differentiation of a distribution
on the whole real line corresponds to multiplication by $z$.
This proves \eqref{eq:tests} without requiring pointwise convergence.
\end{proof}

\section{Simultaneous oscillation of the limiting distributions}
\label{sec:random}

For a single real noise with $\theta=-1/2$, Davidson
\cite[Lemmas 4.2 and 4.3]{Dav} proved local oscillation by splitting
the noise and estimating the small-ball probability of a smoothed
distribution. We give the argument for the full vector, including
its derivatives. The crucial additional step is to choose a direction
measurably from the subspace left by earlier intervals.

\begin{proposition}\label{prop:sim}
Under \eqref{eq:threshold}, almost surely, for every nonempty open
interval $I\subset(0,\infty)$ and every $0\ne u\in\R^{D_*}$,
$u\cdot\V$ is not a locally finite signed measure on $I$.
In particular there are nonnegative $\varphi_+,\varphi_-\in\test(I)$
on which it takes strictly positive and strictly negative values,
respectively.
\end{proposition}

\subsection{Splitting the noise}
Fix $b>0$. Denote by $\mathcal R_{j,b}$ the expression
\eqref{eq:analytic} with the noise restricted to $(0,b)$, keeping
the same power $z^{\theta_j}$, and by $w_{j,b}$ its inverse.
Let
\[
 U_{j,b}=\1_{(b,\infty)}(t)t^{-1/2}\dd W_j(t),\qquad
 Q_{j,b}(z)=\int_b^\infty e^{-zt}\frac{\dd W_j(t)}{\sqrt t},
 \qquad C_{j,b}=\exp(-Q_{j,b}(1)).
\]
Here $U_{j,b}$ is interpreted as a distribution. For instance one
can take the distributional derivative of the continuous process
$\int_b^v t^{-1/2}\dd W_j(t)$ for $v>b$, extended by zero to the
left. Its Laplace transform is $Q_{j,b}$, by integration by parts.
The primitive has at most polynomial growth almost surely, by the
martingale maximal inequality on $[b,2^n b]$ and Borel--Cantelli.

The identity
\[
 \mathcal R_j(z)=C_{j,b}\mathcal R_{j,b}(z)\exp Q_{j,b}(z)
\]
simplifies after inversion on $(b,2b)$. Indeed, for every $\eta>0$
and $\Re z\ge\eta$ we have
\[
 \E |e^{bz} Q_{j,b}(z)|^2\le
          \int_b^\infty e^{-2\eta(t-b)}\frac{\dd t}{t}<\infty .
\]
Also $\exp Q_{j,b}$ has bounded second moment there. As in
Lemma~\ref{lem:inverse}, both functions have almost sure polynomial
growth on each such half-plane. For $Q=Q_{j,b}(z)$,
\[
 e^{2bz}(e^Q-1-Q)=(e^{bz}Q)^2\int_0^1(1-s)e^{sQ}\dd s .
\]
Since $|e^{sQ}|\le\max(1,|e^Q|)$, the inverse of the remainder
$e^Q-1-Q$ is supported in $[2b,\infty)$. Thus on $(b,2b)$,
\begin{equation}\label{eq:split}
 C_{j,b}^{-1}V_j=w_{j,b}+w_{j,b}*U_{j,b}.
\end{equation}
The identity also holds after any fixed number of derivatives.
We will use it simultaneously for positive rational $b$.

The scalar $C_{j,b}$ involves noise to the right of $b$. Conditioning
on the past while leaving it in a prescribed linear combination
would therefore be problematic. Instead, on each sample first
multiply every coordinate belonging to $j$ by $C_{j,b}^{-1}$,
acting on real and imaginary parts together in the complex case.
This is an invertible real change of coordinates. The set of
distributions obtained as the coefficients range over all nonzero
vectors is unchanged, and the right side of \eqref{eq:split} up to
any time $l<2b$ now depends only on noise up to $l$.

\subsection{A singularity at the origin}
The next lemma is the reason for the threshold in
\eqref{eq:threshold}. Local square integrability at zero always
refers to a two-sided neighborhood of zero.

\begin{lemma}\label{lem:L2}
For each fixed $j,b$ with $\theta_j\ge-1/2$, almost surely
$P(\partial)w_{j,b}$ has no $L^2$ representative near zero for
\emph{any} nonzero polynomial $P\in\C[\xi]$.
\end{lemma}

\begin{proof}
First take $P=1$. For $0<h<b$, splitting the integral at $h$ as
above shows that $w_{j,b}$ equals a nonzero scalar multiple of
$w_{j,h}$ on $(-h,h)$. Indeed the nonconstant part of the exponential
of the transform of the noise on $(h,b)$ has inverse supported in
$[h,\infty)$. Thus the event of local square integrability at
zero agrees, up to null sets, with the corresponding event for each
$h=b2^{-n}$. These events are measurable. On any fixed neighborhood
one tests the bound
$|\pair{w_{j,h}}{\varphi}|\le M\|\varphi\|_2$
on countable dense families of smooth compactly supported functions,
then takes the union over integer $M$ and shrinking neighborhoods.
The bound is equivalent to an $L^2$ representative by duality.
The zero-one law for the independent noises on the dyadic subintervals
of $(0,b)$ now applies.

If the event had probability one, then almost surely
\begin{equation}\label{eq:sqrtr}
                   \sqrt r\,\mathcal R_{j,b}(r)\longrightarrow0
                          \quad (r\to+\infty).
\end{equation}
To see this, multiply the distribution by a smooth cutoff equal to
one near zero and supported in a neighborhood with an $L^2$
representative. On the positive half-line the functions
$\sqrt r\,e^{-rt}$ have bounded $L^2$ norm and tend weakly to zero,
as can be seen by testing first away from zero. The remaining
distribution is supported a positive distance from zero. After
damping it by $e^{-t}$ it is tempered. Pairing with $e^{-(r-1)t}$
cut off to the right of a smaller positive distance gives exponential
decay, since each Schwartz seminorm is exponentially small up to a
power of $r$.

On the other hand,
\[
 \log|\sqrt r\,\mathcal R_{j,b}(r)|
   =(\theta_j+1/2)\log r+
       \Re\int_0^b(e^{-rt}-e^{-t})\frac{\dd W_j(t)}{\sqrt t}.
\]
For $r>1$ the second term is a nondegenerate centered real Gaussian,
also for a complex index. The probability that the displayed
quantity is positive is at least $1/2$, contradicting
\eqref{eq:sqrtr}, including at $\theta_j=-1/2$.

Finally, on an interval, $(\partial-\lambda)u\in L^2_{\rm loc}$
implies $u\in L^2_{\rm loc}$. Indeed, after multiplication by
$e^{-\lambda t}$ the equation can be integrated, and the integration
constant is smooth. Factor a nonzero polynomial into linear factors
and apply this implication successively. This is a deterministic
argument for each distribution, so the exceptional set does not
depend on $P$.
\end{proof}

\subsection{One direction chosen from the past}
Let $\F_l$ be the completed sigma-field generated by all the
white noises up to $l$. For the rest of the proof fix $b$ and
write $w_j=w_{j,b}$. In the coordinates on the right of
\eqref{eq:split}, real linear combinations of \eqref{eq:V} have the
form
\begin{equation}\label{eq:Ypol}
 Y_{\mathbf P}=\sum_{j=1}^m \Re\left[
 P_j(\partial)(w_j+w_j*U_{j,b})\right].
\end{equation}
The powers in $P_j$ are drawn from the distinct integers
$q_{j,l}-q_j$ in \eqref{eq:orders}. The coefficients are real at a
real index and complex at a complex index, since
$u\Re Z+v\Im Z=\Re((u-iv)Z)$. The tuples $\mathbf P$ therefore
form a real vector space of dimension $D_*$.

\begin{lemma}\label{lem:one}
Let $b\le l<r<2b$. Suppose $\mathbf P$ is an $\F_l$-measurable
choice of a nonzero tuple. Given $\F_l$, the conditional probability
that $Y_{\mathbf P}$ is a locally finite signed measure on $(l,r)$
is zero almost surely.
\end{lemma}

\begin{proof}
Fix $[s_0,s_1]\subset(l,r)$ of positive length. Take a nonnegative
smooth approximate identity $\psi_\eps$, of integral one, supported
in $[-\eps,\eps]$. Given $\F_l$, choose the first index $j$ with
$P_j\ne0$ and put $u_j=P_j(\partial)w_j$. The distribution $u_j$
is then fixed. For $s_0\le t\le s_1$ and sufficiently small $\eps$,
the value $(Y_{\mathbf P}*\psi_\eps)(t)$ is conditionally real
Gaussian. Indeed the contribution from the new noise of index $j$ is
\[
 \Re\int_l^r (u_j*\psi_\eps)(t-s)\frac{\dd W_j(s)}{\sqrt s}.
\]
Causality makes the integrand vanish for $s>t+\eps$. This formula
also follows directly by pairing $U_{j,b}$ with the smooth kernel
obtained by convolution with the test. The noise through time $l$
contributes only to the conditional mean.

The new increments at distinct indices are independent. For a fixed
$0<\delta<\min(s_0-l,r-s_1)$ the conditional variance is at least
\begin{equation}\label{eq:variance}
 \frac12\int_l^r |(u_j*\psi_\eps)(t-s)|^2\frac{\dd s}{s}
 \ \ge\ \frac{1}{4b}
        \int_{-\delta}^{\delta}|(u_j*\psi_\eps)(v)|^2\dd v .
\end{equation}
The factor $1/2$ accounts for taking the real part in the complex
case. The last integral tends to infinity almost surely, since a
bounded subsequence would have a weak $L^2$ limit representing
$u_j$ on $(-\delta,\delta)$, contrary to Lemma~\ref{lem:L2}.

Let $A=s_1-s_0$, and denote the square root of the last expression
in \eqref{eq:variance} by $\sigma_\eps$. If
$\int_{s_0}^{s_1}|Y_{\mathbf P}*\psi_\eps|\le M$, then on a set of
length at least $A/2$ the absolute value is at most $2M/A$.
By conditional Fubini and the supremum bound for the Gaussian density,
\[
 \Prob\left(\left.
  \int_{s_0}^{s_1}|(Y_{\mathbf P}*\psi_\eps)(t)|\dd t\le M
       \ \right|\ \F_l\right)
 \le \frac{8M}{A\sqrt{2\pi}\,\sigma_\eps}\longrightarrow0 .
\]
No independence in $t$ is needed. A locally finite signed measure
would make these integrals eventually bounded along
$\eps=2^{-n}$ by its total variation on a slightly larger compact
interval. Take the countable union over integer bounds $M$ and
starting indices to conclude.
\end{proof}

\subsection{Eliminating the remaining directions}
\begin{proof}[Proof of Proposition~\ref{prop:sim}]
Fix a rational $b>0$ and an interval with rational endpoints whose
closure lies in $(b,2b)$. Inside this interval choose $D_*$ disjoint
open intervals $(l_h,r_h)$ in increasing order with disjoint closures.
Inside each choose a smaller nonempty open interval $J_h$ with
$\overline J_h\subset(l_h,r_h)$.

Let $E_0$ be the full real coefficient space in \eqref{eq:Ypol}.
For $h=1,\ldots,D_*$ let $E_h$ consist of the tuples in $E_{h-1}$
for which a finite $M$ exists such that
\begin{equation}\label{eq:survive}
 |\pair{Y_{\mathbf P}}{\varphi}|\le M\|\varphi\|_\infty
          \qquad(\varphi\in\test(J_h),\ \varphi\ \text{real}).
\end{equation}
This is a linear subspace. By the representation theorem for bounded
linear functionals on $C_0(J_h)$ the bound is equivalent to being
a finite signed measure there. In particular, a locally finite signed
measure on the original interval would satisfy all these conditions.

We detail the measurability needed to pass from one direction to a
whole subspace. The conditions for $E_{h-1}$ use only $\F_{l_h}$
by \eqref{eq:split} in the new coordinates. For each earlier interval
use countable test families dense in the smooth test function topology,
obtained by exhausting it by compact subintervals. On the unit sphere,
and with one common integer bound $M$ for all earlier intervals,
the conditions are countably many random closed inequalities.
For any deterministic compact subset of the sphere, feasibility of
the first $n$ inequalities is measurable. Minimize the maximum of
their left sides minus their respective bounds on that compact set,
using a fixed countable dense subset to compute the infimum.
Compactness then gives feasibility of all the inequalities by
intersection over $n$.

It follows that $\{E_{h-1}\ne0\}$ is measurable by taking the union
over $M$. On this event take the first feasible $M$. Intersect the
sphere successively with closed balls of radii $2^{-n}$ and rational
centers, at each stage taking the first ball that preserves feasibility
together with all preceding restrictions. The tests just described
are measurable for each of the countably many possible finite lists
of balls. The nested compact feasible sets have diameters tending
to zero, so their unique common point is an $\F_{l_h}$-measurable
unit tuple in $E_{h-1}$.

Extend the choice by a fixed unit tuple on $\{E_{h-1}=0\}$.
Apply Lemma~\ref{lem:one} to $J_h$, whose left endpoint is at least
$l_h$, so the selected tuple is measurable at that endpoint.
Almost surely the tuple fails \eqref{eq:survive}. Hence, whenever
$E_{h-1}\ne0$, the inclusion $E_h\subset E_{h-1}$ is strict.
After $D_*$ steps we have $E_{D_*}=0$ almost surely.

The invertible change in \eqref{eq:split} gives the same conclusion
for the original coordinates. Take a countable intersection over
the rational choices of $b$ and the initial interval. Every open
subinterval of $(0,\infty)$ contains one of these intervals.
Finally, a distribution nonnegative on all nonnegative tests is
a locally finite positive measure. Indeed one can dominate tests
supported on a fixed compact set by their sup norm times a fixed
nonnegative cutoff equal to one there. Applying this observation to
both signs proves the last assertion.
\end{proof}

\section{Returning to the arithmetic sums}\label{sec:return}

\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
Fix an integer $B\ge1$ and choose $B+1$ disjoint open intervals
$J_0,\ldots,J_B$ with disjoint closures, in order inside $(c,d)$.
In each take a countable dense family $(\varphi_{h,i})_{i\ge1}$ of
nonnegative smooth tests with compact support in $J_h$.
For a real vector of distributions $\mathbf Y$ put
\[
 v_{h,i}=\pair{\mathbf Y}{\varphi_{h,i}},\qquad
 M_n(\mathbf Y)=\min_{\|u\|=1}\ \min_{0\le h\le B}\
           \max_{1\le i\le n}(-1)^h u\cdot v_{h,i}.
\]
This is a continuous function of the finite array of pairings.
Indeed, changing every vector by at most $\delta$ in Euclidean
norm changes $M_n$ by at most $\delta$.

By Proposition~\ref{prop:sim}, almost surely for every unit $u$ one
can choose one test in each $J_h$ giving the prescribed strict signs
for $u\cdot\V$. The same tests work on a neighborhood of $u$.
A finite cover of the sphere, followed by taking the minimum of a
positive continuous function on it, gives
\[
              \Prob\left(\bigcup_{n\ge1}\{M_n(\V)>0\}\right)=1 .
\]
The events increase with $n$. For $\eps>0$, first fix a deterministic
$n$ with $\Prob(M_n(\V)>0)>1-\eps$. By
Proposition~\ref{prop:tests} and the open-set inequality for weak
convergence,
\[
 \liminf_{X\to\infty}\Prob\bigl(M_n(\Zvec_D)>0\bigr)\ge
               \Prob\bigl(M_n(\V)>0\bigr)>1-\eps .
\]
Only a fixed finite set of tests has been used in this limit.

A strictly signed integral against a nonnegative test gives a value
of the same strict sign in its support. This remains true for the
piecewise continuous kernels, with the sampling point chosen off a
null set. Thus all directions in $\Zvec_D$ have at least $B$ sign
changes. By Proposition~\ref{prop:compact}, the normalizing factors
are nonzero with probability $1-o(1)$. Multiplication by a nonzero
complex scalar is an invertible real map on its two coordinates.
Together with the powers of $a$ and the basis change
\eqref{eq:orders}, the normalization is therefore a single invertible
matrix independent of $v$. Its inverse need not be uniformly bounded.
Reversing the order by $x=e^{-v/a}$ preserves the number of changes.
Letting $\eps\downarrow0$ gives a failure probability $o(1)$ under
each auxiliary measure. Lemma~\ref{lem:sampling} transfers this bound
to the original samples, proving \eqref{eq:one}.

For \eqref{eq:many} divide the range of $-\log x$ into the complete
blocks $(2^hT_-,2^{h+1}T_-)$, $0\le h<J$, where
$J=\lfloor\log(T_+/T_-)/\log 2\rfloor$. For every fixed $B$, the
probability that the minimum count on a block is less than $B$ is
$o(1)$ uniformly over these blocks. Otherwise a deterministic sequence
of offending blocks would contradict \eqref{eq:one} with $c=1,d=2$.
The expected fraction of bad blocks tends to zero, so the same holds
in probability. This needs no independence across blocks.

For any one direction, the counts on disjoint ordered intervals can
be added. In concatenating two alternating strings one need only
discard the first point of the second string if the adjoining signs
agree. The total number of changes is therefore at least the sum
of the separate counts. With probability tending to one, every
direction has at least $BJ/2$ changes. Since $B$ is arbitrary, this
proves \eqref{eq:many}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:wide}]
Use \eqref{eq:many} with $T_-=2L^\alpha$ and $T_+=L^\beta/2$.
For large $X$ these intervals lie inside the stated ranges for every
$q\in(X,2X]$, with room to take integer parts in the sharp sum.
Moreover
\[
 \log(T_+/T_-)=(\beta-\alpha)\log L-\log4,\qquad
 \log\log q=\log L+o(1)
\]
uniformly there. The changes of variables and coordinates of
Section~\ref{sec:applications} give the two assertions about infima.
For the last assertion take $(u,v)=(0,1)$ and use
\eqref{eq:fekete} with $t=e^{-1/y}$. The denominator is positive
and $t$ increases with $y$. Writing $H=\log q$, we have
\[
 \log\frac1{1-t}=\log y+O(1/y).
\]
Thus the inner window $H^{\alpha'}<\log y<H^{\beta'}$ for any
$\alpha<\alpha'<\beta'<\beta$ maps inside the stated window for
large $q$. Each strict change of sign there gives a distinct
sign-changing zero.
\end{proof}

\appendix
\section{A comparison at short lengths}\label{sec:comparison}

We explain precisely which part of Theorem~\ref{thm:char} can be
recovered by combining the random model results of Pouly and
Davidson with elementary information on residue classes. This
appendix is independent of the proof of the main theorems.

Fix $0<\delta<1$ and suppose
\begin{equation}\label{eq:small}
                    Y=e^{dT}\le\delta\log X,\qquad T\to\infty .
\end{equation}
We use $Y$ locally in this appendix, in place of the cutoff
\eqref{eq:params}. For both arithmetic samples, the following
argument gives $\Sc_{J_T}(S_\chi)\inprob+\infty$ and
$\Sc_{J_T}(A_\chi)\inprob+\infty$ separately.

\subsection*{An independent sign at each prime}
Let $f$ be completely multiplicative with independent fair signs
at the primes. Put $\ell=\log Y$ and
\[
 F_Y(s)=\prod_{p\le Y}(1+f(p)p^{-s}),\qquad F=F_Y(1/2)>0,\qquad
 R_Y(z)=\frac{F_Y(1/2+z/\ell)}{F}.
\]
Under the original probability law, the case $r=0$ of
\cite[(2.3), Lemma 3.1 and Proposition 3.2]{Pou} gives
$\|R_Y(1+it)\|_2\ll(2+|t|)^C$ and convergence in law on compact
sets to
\begin{equation}\label{eq:pou}
 G_0(z)=\exp\left\{
 \int_0^1(e^{-zt}-1)\frac{\dd W(t)}{\sqrt t}
 +\frac12\int_0^1(1-e^{-2zt})\frac{\dd t}{t}\right\}.
\end{equation}
We use only the ratio limit and bound. The continuous path limit
for the normalized unweighted sum in \cite[(2.5), Theorem 2.1]{Pou}
uses a change of probability with $r>1$.

Let $a_Y(n)$ be the coefficients of $F_Y(s)\zeta(2s)$.
Writing $n=mk^2$ uniquely with $m$ squarefree shows that
$|a_Y(n)|\le1$ and $a_Y(n)=f(n)$ for $n\le Y$.
Take $h(t)=\1_{(0,1]}(t)$ or $e^{-t}$, and write $H_h=\MM h$.
Define
\[
 C_Y(u)=\frac{Y^{-u/2}}{F}\sum_{n\ge1}a_Y(n)h(nY^{-u}).
\]
For $z=1+it$ and $s=1/2+z/\ell$, absolute convergence gives
\begin{equation}\label{eq:shorttransform}
 \int_\R e^{-zu}C_Y(u)\dd u
      =R_Y(z)\,\frac{\zeta(1+2z/\ell)}{\ell}\,H_h(s).
\end{equation}
The deterministic factor is uniformly bounded on this line, by
$\zeta(1+2/\ell) H_h(1/2+1/\ell)/\ell$, and tends on compact
segments to $H_h(1/2)/(2z)$. Fourier inversion against finitely
many smooth compactly supported tests, using the polynomial bound
above to discard the tails, gives joint convergence of the pairings
to those of the inverse transform of $H_h(1/2)G_0(z)/(2z)$.

To identify its signs use the same real noise on $(0,1)$ in
Davidson's truncated transform
\[
 R_1^*(z)=z^{-1/2}\exp\int_0^1(e^{-zt}-e^{-t})
                                      \frac{\dd W(t)}{\sqrt t}.
\]
On $\Re z>0$ one has, with a positive random constant $C(W)$,
\[
 \frac{G_0(z)}{z}
 =C(W)R_1^*(z)
       \exp\left(\frac12\int_1^\infty e^{-2zt}\frac{\dd t}{t}\right).
\]
Indeed the difference of the noise exponents is independent of $z$.
The deterministic exponent in \eqref{eq:pou} has derivative
$(1-e^{-2z})/(2z)$, as does
$\frac12\log z+\frac12\int_1^\infty e^{-2zt}\dd t/t$.
The difference is real at $z=1$. The last exponential in the
displayed identity, minus one, has inverse supported in $[2,\infty)$,
by expansion into convolution powers. By the decomposition in
\cite[\S4.1]{Dav}, on $(0,1)$ the inverse of $R_1^*$ agrees up to
a positive random scalar with the inverse of Davidson's full
transform. Lemma 4.3 of \cite{Dav} therefore gives both strict signs
on every open subinterval of $(0,1)$.

For any fixed number of alternations, take ordered disjoint test
intervals inside $(c/d,1)$. The strict sign conditions on nonnegative
tests form a countable union of open conditions using dense test
families. In the limit this union has probability one. A finite
subfamily therefore suffices with probability arbitrarily close
to one, and the same lower bound holds in the limit inferior for
$C_Y$. We can make the resulting event depend only on the signs at
$p\le Y$ and work for every continuation by coefficients bounded by
one. In fact, on each fixed finite test family all supports lie
below some $u_0<1$. For the sharp cutoff there is no tail beyond
$Y$. For the exponential weight the unnormalized tail is
$O(Y^{u_0}\exp(-Y^{1-u_0}))$, and
\[
 \E F^{-1}=\prod_{p\le Y}(1-p^{-1})^{-1}\ll\log Y.
\]
Thus the maximum possible change of any of the finitely many
normalized pairings tends to zero in probability. One may require
a fixed small positive margin in the strict inequalities first and
then let the margin decrease to zero.

\subsection*{Arithmetic sampling}
Set $M=8\prod_{3\le p\le Y}p$, with the product over primes. By
\eqref{eq:small} and the prime number theorem,
$M\le X^{\delta+o(1)}$. On the reduced residue classes modulo $M$
the Legendre signs $(\frac pP)$ for $p\le Y$ have the independent
fair law. Indeed after fixing $P\bmod8$, quadratic reciprocity
leaves independent signs at the odd primes by the Chinese remainder
theorem, and the four odd classes modulo $8$ give the two signs at
$2$ equally often. Hence the bad reduced classes have proportion
$o(1)$. The Brun--Titchmarsh inequality \cite[Theorem 2]{MV} bounds
the number of primes in any one class in $(X,2X]$ by
$O_\delta(X/(\varphi(M)\log X))$. This proves the assertion for
primes, including any fixed reduced progression.

For the other sample first use all residue classes of $D$ modulo $M$.
The law of $(\frac Dp)$ is obtained from the independent signs by
independently setting the value at $p$ to zero with probability $1/p$.
This includes $p=2$. Let $E$ be this random set of primes, chosen
once for all $Y$. Almost surely $\sum_{p\in E}p^{-1/2}<\infty$,
since its expectation is finite. Conditional on such an $E$, multiply
$F_Y(s)\zeta(2s)$ by
\[
 J_Y(s)=\prod_{\substack{p\le Y\\p\in E}}(1-f(p)p^{-s}),
\]
and replace $F$ by $FJ_Y(1/2)$. This removes the entire local
factor at each deleted prime and keeps the coefficients bounded by
one. In \eqref{eq:shorttransform} the new multiplier is
$J_Y(s)/J_Y(1/2)$. By absolute convergence it tends to one uniformly
on compact segments and is bounded on the whole line by a constant
depending only on $E$. The reciprocal $1/J_Y(1/2)$ has the same
bound. The argument therefore applies conditionally, and bounded
convergence removes the conditioning. Counting complete periods
and a remainder of length less than $M=o(X)$ gives $o(X)$
exceptions. Restricting to fundamental discriminants of either
sign preserves this bound.

The modulus in this argument satisfies $\log M\sim Y$.
For $T=(\log X)^\alpha$ with $0<\alpha<1$, we have $M>X$
even after shrinking the window by fixed factors in $\log y$.
The argument also treats the two weights separately, since their
first limits in \eqref{eq:shorttransform} are proportional.

\section*{Lean formalization}
The \href{https://github.com/Tom-MengTong/lean-math-papers/tree/ceef42b7cf8eb4b451c5b1acaa6c50f54d27a877/papers/quadratic-twists-local-signs}{Lean~4 companion} is on GitHub at
\href{https://github.com/Tom-MengTong/lean-math-papers/tree/ceef42b7cf8eb4b451c5b1acaa6c50f54d27a877/papers/quadratic-twists-local-signs}{\texttt{Tom-MengTong/lean-math-papers}}
(commit \texttt{ceef42b7}). In the namespace \texttt{LocalSigns},
\texttt{theorem\_2\_1\_holds} proves the transfer criterion
with \eqref{eq:euler} written as the coefficient recurrence obtained
by logarithmic differentiation. The code derives
Theorem~\ref{thm:char} and the character-sum and Fekete conclusions of
Corollary~\ref{cor:wide} without additional hypotheses.
For the polynomial it counts distinct roots of odd multiplicity.
It also treats the unsmoothed sum at integer points in the wider window.

The proofs of Theorem~\ref{thm:cusp} and the cusp-form part of
Corollary~\ref{cor:wide} in \texttt{LocalHecke.lean} use the hypothesis
\texttt{NewformInputsLocalAll}. This requires one
family of data satisfying multiplicativity, reality at the real indices,
the local Euler factor conditions, the first two prime-sum relations
of \eqref{eq:orth}, and spanning by oldforms and their conjugates.
Section~\ref{sec:applications} supplies these data on paper, including
the passage from Rankin--Selberg products to the two prime sums.
Lean derives the third relation of \eqref{eq:orth}.

For Proposition~\ref{prop:compact}, Lean proves joint convergence of weighted
integrals and simultaneous nonvanishing with probability tending to one.
It defines the inverse transforms
of Lemma~\ref{lem:inverse} by their action on tests.
For Lemma~\ref{lem:one} it rules out bounded mollified $L^1$ norms,
and for Proposition~\ref{prop:sim} it obtains tests of both signs
simultaneously in all directions. The companion omits
Remark~\ref{rem:coprime}, Corollary~\ref{cor:integrals}
and Appendix~\ref{sec:comparison}.

\newpage
\section*{Acknowledgments}
OpenAI's ChatGPT and Codex assisted with the development and checking
of the arguments, the literature search and the writing of the paper.
Anthropic's Claude reviewed an earlier draft and produced the Lean
formalization. Codex compared the formal statements with the manuscript,
rebuilt the project and replayed its declarations through the Lean kernel.
Claude and Google's Gemini also assisted with the literature search.
The author is responsible for the mathematical content and the references.

\end{document}